\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ee}{\mathrm e}
\newcommand{\Torus}{\mathbb T}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\sfpart}{sf}
\title{Predicting the Gauss circle error at prime-scaled radii}
\author{Marcin Bartosiak}
\date{December 6, 2026}
\begin{document}
\maketitle

\begin{abstract}
Count the lattice points in each of two disks whose radii are determined by
the same prime \(p\equiv3\pmod4\). How much does one counting error tell us
about the other? At radii \(p\) and \(p\sqrt3\), the normalized errors are
independent in the limit. At \(p\sqrt2\), the error explains \(51.3\%\)
of the limiting variance at \(p\). Once this second reading is known,
any fixed finite list of additional readings at \(p\sqrt{2j}\) leaves the
optimal mean-square prediction unchanged in the limiting law. We prove
a rectangle discrepancy bound of order \((\log\log T)^{-1/8}\) for each
fixed family of radii \(p\sqrt a\), \(a\) a positive integer and \(p\le T\).
A mean-square approximation for closed disks gives the same variance gain
for the fixed affine predictor averaged over the primes.
\end{abstract}

\section{Two readings of the same prime}
Let \(N(r)=\#\{(u,v)\in\mathbb Z^2:u^2+v^2\le r^2\}\) and write
\[
 e(r)=\frac{N(r)-\pi r^2}{\sqrt r}\qquad(r>0).
\]
Choose \(p\) uniformly from the primes at most \(T\) that are congruent to
\(3\) modulo \(4\). We use this same \(p\) in every disk. As \(T\) grows,
the pair \((e(p),e(p\sqrt3))\) converges to a product law. In particular,
specifying that the second error lies in any fixed interval of positive
limiting probability leaves the limiting distribution of the first unchanged.

The radius \(p\sqrt2\) behaves differently. Write \(W_a\) for the limiting
reading at \(p\sqrt a\), \(\mu_a=\E W_a\), \(X=W_1-\mu_1\) and
\(Y=W_2-\mu_2\). The best mean-square predictor of \(X\) from \(Y\) is
\(2^{-3/4}Y\). The remaining error has a conditional symmetry which
persists when more even squared-radius scales are observed.

\begin{theorem}[Prediction from even scales]\label{thm:prediction}
Fix a finite set \(J\) of positive integers. Let \(b=2^{-3/4}\) and write
\(\mathcal F_J=\sigma(Y,(W_{2j})_{j\in J})\) for the observations.
Given \(\mathcal F_J\), the law of \(X-bY\) is symmetric about zero
almost surely. Consequently
\[
 \E[X\mid\mathcal F_J]=bY,\qquad
 \frac{\Var(X)-\E[(X-bY)^2]}{\Var(X)}
 \ \in\ (0.5129526,\,0.5129530).
\]
\end{theorem}

In particular, for any square-integrable function \(g\) of these observations,
\[
 \E[(X-g)^2]=\E[(X-bY)^2]+\E[(bY-g)^2].
\]
There is a corresponding assertion about the errors one actually samples.
Denote the empirical expectation on the indicated primes by \(\E_T\).

\begin{corollary}[Risk on the primes]\label{cor:risk}
For \(A_0(t)=\mu_1+b(t-\mu_2)\),
\[
\begin{aligned}
 \lim_{T\to\infty}\E_T[(e(p)-\mu_1)^2]&=\Var(X),\\
 \lim_{T\to\infty}\E_T[(e(p)-A_0(e(p\sqrt2)))^2]&=\E[(X-bY)^2].
\end{aligned}
\]
Thus the limiting fractional reduction in mean-square loss lies in the
interval of Theorem~\ref{thm:prediction}.
\end{corollary}

\section{The arithmetic criterion and the prime limit}
For a positive integer \(a\), let
\[
 \iota(a)=\prod_{\substack{q\ {\rm prime},\ q\equiv3\ (4)\\
                            v_q(a)\ {\rm odd}}}q .
\]
The empty product is one. In particular \(\iota(1)=\iota(2)=1\) and
\(\iota(3)=3\).

\begin{theorem}[A common-prime joint law]\label{thm:joint}
Fix distinct positive integers \(a_1,\ldots,a_d\) and set
\(V_p=(e(p\sqrt{a_i}))_{i=1}^d\).
There is a random vector \(W=(W_{a_i})_{i=1}^d\) such that, with
\(\Prob_T\) denoting the prime sampling measure above,
\[
 \sup_{B}\left|\Prob_T(V_p\in B)-\Prob(W\in B)\right|
   =O_{a_1,\ldots,a_d}\big((\log\log T)^{-1/8}\big),
\]
where \(B\) ranges over axis-parallel rectangles. Subvectors belonging
to different values of \(\iota\) are mutually independent. Two coordinates
with the same value of \(\iota\) have strictly positive covariance.
\end{theorem}

\paragraph{Relation to earlier work.}
Bleher, Cheng, Dyson and Lebowitz fix the centre of one disk and give
\(R/T\) a probability density on \([0,1]\). Their Theorem~3.6 constructs
the limiting law from periodic functions indexed by squarefree
integers \cite{BCDL}. For the centred disk, Lamzouri's Theorem~1.5
bounds the scalar distribution discrepancy by
\(O((\log\log\log T)^{5/4}/(\log\log T)^{3/4})\) when the squared
radius is uniform on \([T,2T]\) \cite{Lamzouri}. In these continuous
models the harmonics with integer frequency in the radius also oscillate.
At radius \(p\sqrt a\) it is the harmonics with \(\sqrt{an}\) integral
that supply the mean, where \(n\) is the original squared norm.

Kimmel's Theorem~1.2 computes covariance for two smooth,
positively curved convex domains under a common continuous dilation
\cite{Kimmel}. For disks of radii \(\sqrt{a_i}\), his support frequencies
are \(\sqrt{a_i}\,|v|\) for dual lattice vectors \(v\ne0\).
Matching them gives the equation \(a_i m=a_j n\) that appears below.
In the prime average, centering removes its square solutions. The
conditional mean requires a further fact about the shared harmonics,
the parity symmetry in Section~\ref{sec:symmetry}.

For a discrete comparison, Fomenko sums the circle discrepancy over
squared radii \(k\le x\) divisible by a specified prime \cite{Fomenko}.
Guo and Li take the prime itself as the argument in the divisor problem,
obtaining an asymptotic for the sum of the squared divisor errors
\(\sum_{p\le x}\Delta(p)^2\) over all primes \cite{GuoLi}. Here the
squared radii are \(a_i p^2\), with one varying prime in every component,
and the statistic is their joint distribution.

\paragraph{Contributions and AI use.}
I asked whether lattice-point counts at larger radii could be used to
reconstruct the count in a smaller disk, and whether small counting errors
at the chosen radii could accumulate to produce a large error in the smaller
disk. Working in OpenAI Codex, GPT-6 Astra (ultra effort) developed
the reconstruction method, chose to study radii \(p\sqrt a\) with the same
prime \(p\equiv 3\pmod 4\) across a fixed family of positive integer scales
\(a\), and proved a joint limiting law for the normalized counting errors.
When I asked what the positive covariance between two of those errors implied
for prediction, GPT-6.2 Astra (xhigh effort) derived the optimal
predictor of the error at \(p\) from the error at \(p\sqrt2\) in the limiting
law and showed that it explains approximately 51.3\% of the variance.
GPT-6.2 Astra also drafted the manuscript and formalized its main results
in Lean.

\section{The shared phases and the independence criterion}\label{sec:model}
Let \(r_2(n)\) count the
ordered signed representations of \(n\) as a sum of two squares. For each
squarefree \(c>1\) take an independent uniform phase \(U_c\in\mathbb R/\mathbb Z\)
and set \(U_1=0\). Write \(an=k^2c\) with \(c\) squarefree. Then
\[
 W_a=\lim_{H\to\infty}\frac1\pi\sum_{n\le H}
   \frac{r_2(n)}{n^{3/4}}\cos(2\pi kU_c-3\pi/4)
 \quad\text{in }L^2 .
\]
The phase for a given \(c\) is shared by every occurrence of that radical.
The terms with \(c=1\) give the mean. We first justify the series and
the independence assertions. Appendices~\ref{app:tail} and
\ref{app:rect} identify this vector with the limit for closed disks.

Write \(w_n=r_2(n)n^{-3/4}\). Jacobi's identity gives
\(r_2(n)/4=\sum_{h\mid n}\chi_4(h)\), where \(\chi_4\) is the
nonprincipal character modulo four \cite[27.13.5--7]{Jacobi}.
The sum is multiplicative. At a prime power \(q^v\) its value is
\(1\) at \(q=2\), \(v+1\) at \(q\equiv1\bmod4\), and
\(\mathbf1_{2\mid v}\) at \(q\equiv3\bmod4\). Thus a norm is
represented precisely when its inert prime exponents are even. We call
primes \(1\bmod4\) split and primes \(3\bmod4\) inert.

For \(a=t^2s,\ n=h\ell^2\), with \(s,h\) squarefree, put
\(g=(s,h)\). Then
\[
 c=sh/g^2,\qquad k=tg\ell,\qquad \sqrt{an}=k\sqrt c.
\]
The map \(h\mapsto c\) is its own inverse, as it toggles the primes
of \(s\) in the squarefree factorization. It sends just \(h=s\) to \(1\).
In particular
\begin{equation}\label{eq:mean}
 \mu_a=-\frac1{\pi\sqrt2}\sum_{\ell\ge1} w_{s\ell^2}.
\end{equation}
The radical \(c\) can be unrepresented even when \(n\) is represented.
For a fixed \(a\), distinct nonsquare \(an\) give distinct pairs \((c,k)\).
On one uniform phase the inner product of two cosines with our common
phase shift is \(\tfrac12\mathbf1_{k=k'}\). Terms on different phases
are centered and independent.

Here and below \(H\) cuts off the original squared norm \(n\). Let
\(W_{a,H}\) denote the displayed series through \(H\). If \(\tau=d_2\)
and \(d_j(n)\) counts ordered factorizations into \(j\) positive factors,
comparison at prime powers gives
\(\tau(n)^2\le d_4(n)\), \(\tau(\ell^2)\le d_3(\ell)\).
Counting the last factor gives
\(\sum_{n\le u}d_j(n)\le u(1+\log u)^{j-1}\).
Partial summation, using \(r_2(n)\le4\tau(n)\) and
\(\tau(s\ell^2)\le\tau(s)\tau(\ell^2)\), yields for \(H\ge 2\)
\begin{equation}\label{eq:divtails}
 \sum_{n>H} w_n^2\ll H^{-1/2}\log^3(2H),\qquad
 \sum_{s\ell^2>H}w_{s\ell^2}\ll_a H^{-1/4}\log^2(2H).
\end{equation}
For the second inequality sum \(\ell^{-3/2}d_3(\ell)\) above
\(\sqrt{H/s}\), bounding the entire series if \(H<s\).
The deterministic series therefore converges absolutely and the other
terms converge unconditionally in \(L^2\) by orthogonality. In particular
\begin{equation}\label{eq:modeltail}
 \E|W_a-W_{a,H}|^2
 =|\mu_a-\E W_{a,H}|^2+
   \frac1{2\pi^2}\sum_{\substack{n>H\\ an\ {\rm nonsquare}}}w_n^2
 \ll_a H^{-1/2}\log^4(2H).
\end{equation}

Across two scales the inner product is nonzero exactly when both the
radical and the harmonic agree. Taking limits of the finite inner products gives
\begin{equation}\label{eq:cov}
 \Cov(W_{a_i},W_{a_j})=\frac1{2\pi^2}
 \sum_{\substack{a_i m=a_j n\\a_i m\ {\rm nonsquare}}}w_m w_n .
\end{equation}
Each \(m\) matches at most one \(n\) and conversely, so Cauchy--Schwarz
and \eqref{eq:divtails} give absolute convergence. For a represented
\(h\), multiplication by its squareclass preserves the inert signature
of \(s\). Conversely, any squarefree \(c>1\) with that signature comes
from the represented \(h=\sfpart(sc)\), where \(\sfpart\) denotes the
squarefree part. Each subvector of one signature is therefore measurable
on its own set of phases (take almost surely converging subsequences of
the \(L^2\) prefixes). The coordinate sigma-algebras for distinct
signatures are independent under product measure.

Suppose the signatures agree and put \(l=\operatorname{lcm}(a_i,a_j)\).
At every inert prime the two exponents have the same parity, so both
\(l/a_i\) and \(l/a_j\) have even inert exponents. Choose a split prime
\(q>\max(a_i,a_j)\). The norms \(m=ql/a_i\) and \(n=ql/a_j\) are
represented, and their common value \(a_i m=ql\) contains \(q\) exactly
once. This gives a positive summand in \eqref{eq:cov}, whose remaining
terms are nonnegative. For scales \(1,2\), already \(m=2,n=1\) gives
such a match.

\section{Why further even readings give the same prediction}\label{sec:symmetry}
The map \((u,v)\mapsto(u-v,u+v)\) is a bijection from representations
of \(n\) to those of \(2n\). Its inverse is integral because two squares
of even sum have the same parity. Thus \(r_2(2n)=r_2(n)\). In the
representation of \(X\), the centered terms of even original norm sum to
\(bY\), with the same phase and harmonic at each matched norm.
At cutoff \(H\) the matched norms use exactly the prefix through
\(\lfloor H/2\rfloor\) in the second coordinate. The residual
\(D=X-bY\) consists of odd nonsquares.

Translate each \(U_c\) for odd \(c>1\) by \(1/2\). Every harmonic of
\(D\) has odd \(k\) and changes sign. In a reading \(W_{2j}\), an odd
\(c\) in \(2jn=k^2c\) forces \(k\) to be even, so the translation fixes
all the observations. It preserves product Haar measure and passes to
the \(L^2\) limits. For every bounded measurable observation function
\(f\) and bounded Borel function \(v\),
\(\E[fv(D)]=\E[fv(-D)]\). Testing the indicators of half-lines with
rational endpoints determines the conditional distributions on a common
set of full measure. In particular \(\E[D\mid\mathcal F_J]=0\).
Orthogonality to every square-integrable observation function gives the
loss decomposition after Theorem~\ref{thm:prediction}. The residual has
positive variance, as the odd norm \(5\) has positive coefficient.

To compute the gain, put \(x=b^2\),
\(S=\sum_{n\ge1}r_2(n)^2n^{-3/2}\) and
\(A=\sum_{k\ge1}r_2(k^2)^2k^{-3}\). Orthogonality of distinct
nonconstant harmonics gives \(2\pi^2\Var(X)=S-A\) and
\(2\pi^2\Var(Y)=S-xA\), since \(2n\) is a square precisely for
\(n=2k^2\), and \(r_2(2k^2)=r_2(k^2)\). The explained fraction is
\begin{equation}\label{eq:gain}
 \frac{b^2\Var(Y)}{\Var(X)}=\frac{x(S-xA)}{S-A}.
\end{equation}

\subsection{Evaluation of the variance fraction}
Write \(s=3/2\) in this calculation, and
\(\beta(s)=L(s,\chi_4)=\sum_{j\ge0}(-1)^j(2j+1)^{-s}\).
The local factors of \(S/16\), with \(z=q^{-s}\), are
\((1-z)^{-1}\) at \(2\), \((1+z)/(1-z)^3=\sum_{v\ge0}(v+1)^2z^v\)
at split primes, and \((1-z^2)^{-1}\) at inert primes. For \(A/16\)
use \(z=q^{-3}\). Its split factor is
\(\sum_{v\ge0}(2v+1)^2z^v=(1+6z+z^2)/(1-z)^3\). Every other
factor is \((1-z)^{-1}\). Multiplication of these absolutely convergent
products gives
\begin{equation}\label{eq:euler}
 S=\frac{16\zeta(s)^2\beta(s)^2}{(1+2^{-s})\zeta(2s)},\qquad
 A=16\zeta(3)\prod_{q\equiv1\ (4)}
       \left(1+\frac{8q^{-3}}{(1-q^{-3})^2}\right),
\end{equation}
where \(q\) runs through primes.

Here are details of a rational enclosure, including the rounding rules
so the endpoints can be reproduced. Set \(M=20000\), \(G=10^{18}\).
On the mesh \(1/G\), enclose \(n^{-3/2}\) between \(t_n/G\) and
\((t_n+1)/G\), with \(t_n=\lfloor\sqrt{\lfloor G^2/n^3\rfloor}\rfloor\).
For \(n^{-3}\) use \(\lfloor G/n^3\rfloor\) in place of \(t_n\).
In each zeta sum include \(1\le n\le M\). For exponent \(u>1\) the
integral test bounds its omitted tail between
\((M+1)^{1-u}/(u-1)\) and \(M^{1-u}/(u-1)\).
For \(u=3/2\) round those endpoints down and up by integer square roots.
For \(\beta(s)\) add the first \(M/2\) differences
\((4j+1)^{-s}-(4j+3)^{-s}\), \(0\le j<M/2\),
with endpoints subtracted in reverse order. Add \([0,(2M+1)^{-s}]\)
for the alternating remainder.

Sieve the primes through \(M\) by crossing off multiples from \(q^2\)
for each surviving \(2\le q\le\sqrt M\). Start two integers \(l=h=G\).
At each surviving \(q\equiv1\bmod4\) in increasing order put
\[
 d=(q^3-1)^2,\quad v=d+8q^3,\qquad
 l\gets\lfloor lv/d\rfloor,\quad h\gets\lceil hv/d\rceil .
\]
The resulting integers are \(1071485120191636017\) and
\(1071485120191637143\). The logarithm of the omitted product is in
\([0,5/M^2]\), since it is bounded by
\(8(1-M^{-3})^{-2}\int_M^\infty t^{-3}\,dt\). Thus the whole product
lies in \([l/G,(h/G)/(1-5/M^2)]\), using \(\exp(u)\le(1-u)^{-1}\)
for \(0\le u<1\). Enclose \(x\) on the same mesh starting at
\(\lfloor\sqrt{\lfloor G^2/8\rfloor}\rfloor/G\). Substituting interval
endpoints in \eqref{eq:euler} gives the outward bounds
\[
 50.156042<S<50.156071,\qquad 20.6077773<A<20.6077777 .
\]
On this box \(0<x<1\), \(S>A\), \(S>2xA\). The derivatives of
\eqref{eq:gain} in \(x,A,S\) have the signs of \(S-2xA\),
\(xS(1-x)\), and \(-xA(1-x)\), respectively. Substitution of the
corresponding endpoints gives \(0.5129526<x(S-xA)/(S-A)<0.5129530\),
as asserted.

\subsection{From model risk to empirical risk}\label{sec:risk}
Write
\[
 F_H(R)=\pi^{-1}\sum_{n\le H}w_n\cos(2\pi R\sqrt n-3\pi/4).
\]
For each fixed \(H\), these polynomials at \(R=p\sqrt{a_i}\) are
continuous functions of \((p\sqrt c\bmod 1)_c\) in a finite torus.
Lemma~\ref{lem:modes} below gives equidistribution there. The square of
any fixed affine combination of the polynomials is bounded and continuous,
so its prime average tends to the model expectation at that cutoff.
To pass to the unbounded errors, fix real \(c_0,c_1,\ldots,c_d\) and set
\(L_p=c_0+\sum_i c_i e(p\sqrt{a_i})\),
\(L=c_0+\sum_i c_i W_{a_i}\). Denote the corresponding prefixes by
\(L_{p,H},L_H\), and the cumulative empirical norm by \(\|\cdot\|_{2,T}\).
The reverse triangle inequality gives
\[
\begin{split}
 \big|\|L_p\|_{2,T}-\|L\|_2\big|
 &\le \|L_p-L_{p,H}\|_{2,T}
 +\big|\|L_{p,H}\|_{2,T}-\|L_H\|_2\big|
 +\|L_H-L\|_2 .
\end{split}
\]
First take the upper limit in \(T\). The middle term vanishes. By
\eqref{eq:cumtail} below, \eqref{eq:modeltail}, and the triangle
inequality, the other two terms together are
\(O_{\mathbf a,\mathbf c}(H^{-1/4}\log^2(2H))\) in this upper limit.
Letting \(H\to\infty\) and squaring proves convergence of the two risks
in Corollary~\ref{cor:risk} by choosing \(L=X\) and \(L=X-bY\).
Optimality among measurable predictors refers to the limiting experiment.

\appendix
\section{A mean-square truncation for closed disks}\label{app:tail}
Throughout the appendices \(\ee(u)=\exp(2\pi i u)\),
\(\|u\|_{\Torus}\) is distance to the nearest integer, and
\(P_3(Z)=\#\{p\le Z:p\equiv3\bmod4\}\), where \(p\) denotes a prime.
A dyadic prime mean always
uses the actual number of primes in \((Z,2Z]\) in the indicated set.
For \(r=1,3\) the prime number theorem in arithmetic progressions
\cite[Cor.~11.21, (11.37), p.~382]{MVI}, at modulus \(4\), gives
\(\pi(Z;4,r)\sim Z/(2\log Z)\), hence the same asymptotic for the
dyadic count. We use both residues to estimate nonnegative squares.

\begin{lemma}\label{lem:tail}
Fix a positive integer \(a\). Put \(B=\lfloor Z^{1/12}\rfloor\),
\(L_Z=\log(2Z)\) and
\[
\begin{split}
 \mathcal E(Z)={}&(Z^{-1/96}+Z^{-7/60})L_Z^{5/2}
 +Z^{-5/12}L_Z^2\\
 &+Z^{-1/12}L_Z^4+Z^{-5/32}L_Z^2+Z^{-3/8}.
\end{split}
\]
For all sufficiently large \(Z\), uniformly for integers \(4\le H<B^2\),
\begin{equation}\label{eq:dyadtail}
 \frac{\sum_{Z<p\le2Z,\ p\equiv3\ (4)}
        |e(p\sqrt a)-F_H(p\sqrt a)|^2}{P_3(2Z)-P_3(Z)}
 \ll_a H^{-1/2}\log^4(2H)+\mathcal E(Z).
\end{equation}
In particular, for fixed \(H\ge4\),
\begin{equation}\label{eq:cumtail}
 \limsup_{T\to\infty}\E_T|e(p\sqrt a)-F_H(p\sqrt a)|^2
 \ll_a H^{-1/2}\log^4(2H).
\end{equation}
\end{lemma}

\subsection{The boundary and the moving upper cutoff}
Set \(P(x)=N(\sqrt x)-\pi x\), so that
\(N(\sqrt x)=1+\sum_{1\le n\le x}r_2(n)\).
Popov's truncated Voronoi formula \cite[Thm.~5, (5.1)--(5.2), p.~69]{Popov}
holds for \(x\ge3\) and integers \(J\ge3\). In our notation it gives
\[
 P(x)=x^{1/4} F_J(\sqrt x)
 +O_\delta(x^{1/2+\delta}J^{-1/2}+J^\delta)
 \qquad(\delta>0).
\]
Indeed, its main term has \(-\cos(2\pi\sqrt{nx}+\pi/4)
=\cos(2\pi\sqrt{nx}-3\pi/4)\), and its remainder is
\(O(\sqrt{x/J}\,\overline r(x)+\overline r(J)\log J)\),
where \(\overline r(u)=\exp(\log u/\log\log u)\).
Its counting function includes the origin and the entire boundary
\cite[(1), (3)]{Popov}. At \(x=ap^2\), division by \(x^{1/4}\)
is exactly the normalization by \(\sqrt{p\sqrt a}\).
Taking \(K(v)=\lfloor v^{3/4}\rfloor\), \(J=K(p)^2\) and
\(\delta=1/32\) gives
\begin{equation}\label{eq:pointtail}
 e(p\sqrt a)-F_{K(p)^2}(p\sqrt a)
 \ll_a p^{-3/16}+p^{-29/64}.
\end{equation}
Both parameters are in the theorem's range even at \(p=3\).
At an integer \(x\) the closed
count exceeds its left limit by \(r_2(x)\) and its half-weighted value
by \(r_2(x)/2\). At \(x=ap^2\) with \(p\equiv3\bmod4\),
\(p\mid u^2+v^2\) forces \(p\mid u,v\), since \(-1\) is a quadratic
nonresidue. Dividing both coordinates by \(p\) gives
\(r_2(ap^2)=r_2(a)\), also for \(p\mid a\). Thus the normalized
closed-to-left jump is exactly \(r_2(a)(ap^2)^{-1/4}\).

\subsection{The lower frequency band}
For a prime exponential sum we use the following form of
Montgomery--Vaughan \cite[Thm.~17.1, (17.28)--(17.29)]{MVII}.
If \((h,q)=1\) and \(|\alpha-h/q|\le q^{-2}\), then
\begin{equation}\label{eq:MV}
 \left|\sum_{v\le N}\Lambda(v)\ee(v\alpha)\right|
 \ll (Nq^{-1/2}+N^{4/5}+(Nq)^{1/2})(\log N)^{5/2}.
\end{equation}
Here \(\Lambda\) is the von Mangoldt function. We will apply the same
approximation at every prefix endpoint \(N\in[Z,2Z]\). Proper prime
powers up to \(2Z\) have total weight \(O(Z^{1/2}L_Z^2)\), by summing
over their exponents. Subtracting prefixes and applying partial
summation with \(1/\log v\) therefore gives, for any subinterval
\(I\subseteq(Z,2Z]\),
\begin{equation}\label{eq:primeest}
 \frac{|\sum_{p\in I}\ee(p\alpha)|}{\pi(2Z)-\pi(Z)}
 \ll (q^{-1/2}+Z^{-1/5}+(q/Z)^{1/2})L_Z^{5/2}
       +Z^{-1/2}L_Z^2 .
\end{equation}
The supremum and total variation of \(1/\log v\) on this interval are
\(O(1/\log Z)\), which cancels the logarithm in the prime count.

Put \(\lambda_n=\sqrt{an}\). For integer \(v\), all the terms with
\(\lambda_n\) integral have the same cosine value \(-1/\sqrt2\).
Their contribution above \(H\) is \(O_a(H^{-1/4}\log^2(2H))\)
pointwise by \eqref{eq:divtails}, even under clipping. Remove them for
the moment. In the square of a cosine sum, a pair with coefficient
\(w_mw_n/(2\pi^2)\) has factor
\[
 \cos(2\pi v(\lambda_m-\lambda_n))-
 \sin(2\pi v(\lambda_m+\lambda_n)).
\]
The zero difference diagonal above \(H\) is
\(O(H^{-1/2}\log^3(2H))\). For \(m\ne n\), any rational sum or
difference of the two remaining roots would be nonzero and the other
combination would be rational by their product \(a(m-n)\). This would
make both roots rational. Hence none of the four roots of
\[
 f(z)=z^4-2a(m+n)z^2+a^2(m-n)^2
\]
is rational. For \(m,n\le B^2\), a reduced \(h/q\) within one of a
root \(\alpha\) satisfies \(|f(h/q)|\ge q^{-4}\), while
\(|f'(z)|\ll_a B^3\) between them. The mean value theorem gives
\(|\alpha-h/q|\gg_a B^{-3}q^{-4}\). For \(m=n\) the sum
\(2\lambda_n\) obeys the same bound, by applying \(z^2-4an\) to obtain
the stronger \( \gg_a B^{-1}q^{-2}\).

Dirichlet approximation with \(Q=\lfloor Z^{3/4}B^{3/4}\rfloor\)
gives \(|\alpha-h/q|\le1/(qQ)\), \(q\le Q\), with a reduced fraction.
Thus \(q\gg_a Q^{1/3}/B\). The first and third terms of
\eqref{eq:primeest} inside parentheses are \(O_a(B^{3/8}Z^{-1/8})\).
The elementary lattice bound \(\sum_{n\le u}r_2(n)\le9u\) for \(u\ge1\)
comes from the enclosing square. Partial summation gives
\(\sum_{n\le B^2}w_n\ll B^{1/2}\). Summing \eqref{eq:primeest} over
the nonconstant phases thus costs at most
\[
 O_a\big((B^{11/8}Z^{-1/8}+BZ^{-1/5})L_Z^{5/2}
                   +BZ^{-1/2}L_Z^2\big).
\]
These are the first three powers of \(Z\) in \(\mathcal E(Z)\).
Together with the diagonal and the squared coherent tail they bound
the mean square of \(F_{B^2}-F_H\) on all primes, at the same radii.
Here and in combining the bands we use the \(L^2\) triangle inequality
to include every mixed product.

\subsection{Near-integer sums and differences of large roots}
The oscillation estimate in the upper band uses integer multipliers.
We first count all pairs close to an integer, retaining the original
coefficients \(w_n\). On \(K<\sqrt n,\sqrt m\le2K\), restrict to
irrational \(\lambda_n,\lambda_m\). For \(0<u\le1/4,\ K\ge1\), and
any \(\eta>0\), we claim
\begin{equation}\label{eq:census}
 \sum_{\substack{m\ne n\\\|\lambda_m-\lambda_n\|_{\Torus}\le u}}w_mw_n
 +\sum_{\|\lambda_m+\lambda_n\|_{\Torus}\le u}w_mw_n
 \ll_{a,\eta} K^{1+\eta}u .
\end{equation}
For a difference order the two roots and count both orders at the end.
If the nearest integer is zero in a nonzero difference, then
\(1\le m-n\ll_a Ku\), giving \(O_a(K^3u)\) ordered choices before
weighting. In every remaining case the nearest integer \(j\) satisfies
\(1\le j\ll_a K\). We have \(\lambda_m=j\pm\lambda_n+O(u)\).
Define integers
\[
 v=a(m-n)-j^2,\qquad D=v^2-4aj^2n .
\]
Squaring the approximate relation gives \(v=\pm2j\lambda_n+O_a(Ku)\),
so \(|v|\ll_a jK\) and \(|D|\ll_a jK^2u\). If \(D=0\), then
\(\lambda_n=|v|/(2j)\) is rational. For fixed \(j,v,D\), one recovers
\(n=(v^2-D)/(4aj^2)\) and \(m=n+(v+j^2)/a\). Hence we can bound the
number of pairs by counting \(v^2\equiv D\bmod 4aj^2\), with nonzero
\(D\) in the indicated range.

For \(b\ge1\) let \(\rho_b(D)\) count the square roots of \(D\) modulo
\(b\). Then
\[
 \rho_b(D)\le4\tau(b)(b,D)^{1/2},\qquad
 \sum_{0<|D|\le U}\rho_b(D)\le8U\tau(b)^2 \quad(U>0).
\]
Indeed, modulo \(r^e\), if \(r^e\mid D\) there are
\(r^{\lfloor e/2\rfloor}\) roots. Otherwise \(v_r(D)\) must be even,
say \(2h\), and each unit root modulo \(r^{e-2h}\) gives \(r^h\)
lifts. There are at most two unit roots for odd \(r\) and at most
four for \(r=2\). To see this, compare two of them using the product of their sum
and difference, whose common divisor divides twice a unit. The Chinese
remainder theorem gives the first inequality. For the second, sum
\(\sqrt d\,2\lfloor U/d\rfloor\) over \(d\mid b\) to bound the sum
of \((b,D)^{1/2}\). This also covers \(U<1\).

At modulus \(4aj^2\) each residue contributes \(O_a(1+K/j)\)
choices of \(v\). The unweighted count for this \(j\) is therefore
\(O_a((1+K/j)jK^2u\,\tau(4aj^2)^2)\). The elementary bound
\(\tau(m)\ll_\delta m^\delta\) follows by absorbing \(e+1\) in
\(r^{e\delta}\) at all large primes and taking a fixed maximum of
\((e+1)r^{-e\delta}\) at each smaller prime. Sum over \(j\ll_a K\)
using \(\tau(4aj^2)^2\ll_{a,\eta}K^{\eta/2}\).
The resulting \(O_{a,\eta}(K^{4+\eta/2}u)\) pairs each have
\(w_mw_n\ll_\eta K^{-3+\eta/2}\), proving \eqref{eq:census}.
This includes the equal-index sum \(2\lambda_n\).

\subsection{The upper band and the cumulative mean}
On each block \(K<\sqrt n\le2K\) starting at \(K=2^j B\), impose
the actual upper bound \(n\le K(v)^2\). It is equivalent to
\(v\ge\lceil\sqrt n\rceil^{4/3}\). Thus the simultaneous support of
two terms on \(Z<v\le2Z\) is one interval of integers. On this interval
the geometric sum at frequency \(\alpha\) has modulus at most
\(\min(Z+1,(2\|\alpha\|_{\Torus})^{-1})\), with value bounded by
\(Z+1\) when the distance is zero. Let \(I_K(v)\) denote the
irrational part of the block, with the factor \(1/\pi\) included.
Expansion of its real square gives the difference diagonal at cost
\(O(Z K^{-1}\log^3(2K))\) by \eqref{eq:divtails}. For both other
phase sums, distances up to \(1/Z\) cost \(O_{a,\eta}(K^{1+\eta})\)
by \eqref{eq:census}. Each shell \(2^h/Z<\|\alpha\|_{\Torus}
\le\min(2^{h+1}/Z,1/4)\) costs the same. Beyond \(1/4\) the kernel
is bounded and the full weight is \(O(K)\) by the lattice bound.
Consequently
\[
 \sum_{Z<v\le2Z}|I_K(v)|^2
 \ll_{a,\eta} Z K^{-1}\log^3(2K)+K^{1+\eta}L_Z.
\]
Restrict the nonnegative squares to primes and divide by their dyadic
count. Restore the integral frequencies, whose squared contribution is
\(O_a(K^{-1}\log^4(2K))\) by \eqref{eq:divtails}. The full block's
prime mean square is then
\[
 \ll_{a,\eta} K^{-1}L_Z^4 + K^{1+\eta}Z^{-1}L_Z^2.
\]
Only \(K\ll Z^{3/4}\) occur. Minkowski's inequality lets us sum the
square roots of these bounds. The decreasing geometric series starts at \(B\), and the
increasing series ends at \(O(Z^{3/4})\). Squaring gives
\[
 \ll_{a,\eta} B^{-1}L_Z^4+Z^{(3/4)(1+\eta)-1}L_Z^2 .
\]
Take \(\eta=1/8\) to get the next two terms of \(\mathcal E(Z)\).
Adding the low band and \eqref{eq:pointtail} in \(L^2\) gives
\eqref{eq:dyadtail} first on all primes. Restricting the nonnegative
squared residual to \(p\equiv3\bmod4\) costs at most the ratio of the
two dyadic counts, which tends to two. The constants are independent of
\(H\) throughout \(4\le H<B^2\).

For \eqref{eq:cumtail}, keep \(H\) fixed. Choose \(Z_0\) so large
that \(H<B^2\) and \(\mathcal E(Z)<\epsilon\) for \(Z\ge Z_0\).
Partition backwards from \(T\) into dyadic intervals with lower
endpoints at least \(Z_0\), weighting each estimate by its actual
prime count. The remaining primes have \(p\le2Z_0\), so the sum of
their squared errors is bounded for this fixed \(H,Z_0\).
Divide by \(P_3(T)\), let \(T\to\infty\), then \(\epsilon\downarrow0\).
This proves Lemma~\ref{lem:tail}.

\section{Quantitative transfer on rectangles}\label{app:rect}
Fix the family \(\mathbf a=(a_1,\ldots,a_d)\) throughout. The two
estimates needed to pass from the phase polynomials to rectangles
control thin strips for the full model and Fourier modes at the primes.

\begin{lemma}\label{lem:density}
Each \(W_a\) has a bounded density.
\end{lemma}
\begin{proof}
In the notation of Section~\ref{sec:model}, the contribution of the
source label \(h\ne s\) is \(B_h(t(s,h)U_c)\), where
\[
 B_h(z)=\pi^{-1}h^{-3/4}\sum_{\ell\ge1}
 r_2(h\ell^2)\ell^{-3/2}\cos(2\pi\ell z-3\pi/4).
\]
This series is uniformly convergent since
\(r_2(h\ell^2)\le4\tau(h)d_3(\ell)\). Integer multiplication preserves
uniform measure on the circle. Distinct \(h\)'s in this one component
therefore give independent complete contributions. Choose \(h=q\), a
split prime different from \(s\). The formula for \(r_2\) gives
\(r_2(q\ell^2)\le2r_2(\ell^2)\) even when \(q\mid\ell\). Thus
\(\|B_q\|_\infty\le C q^{-3/4}\), and its first harmonic alone
contributes \((32/\pi^2)q^{-3/2}\) to its variance.

Let \(V'\) be an independent copy of a bounded real variable \(V\).
When \(2|u|\|V\|_\infty\le1\), apply \(\cos z\le1-z^2/4\) to obtain
\[
 |\E e^{iuV}|^2=\E\cos(u(V-V'))
 \le 1-u^2\Var(V)/2\le\exp(-u^2\Var(V)/2).
\]
For large \(|u|\) take \(Y=(2C|u|)^{4/3}\). There are
\(\gg Y/\log Y\) split primes \(q\in[Y,2Y]\), even after deleting
\(s\), by the fixed-modulus prime number theorem. Factor these finitely
many contributions from the independent remainder. The latter is an
\(L^2\) limit on the complementary coordinates. We obtain
\[
 |\E e^{iuW_a}|
 \le\exp\!\left(-c\,u^2\,Y^{-1/2}/\log Y\right).
\]
This is integrable in \(u\), so Fourier inversion gives a bounded continuous
density. In particular every interval of length \(h\) has probability
\(\le C_a h\).
\end{proof}

\subsection{The finite phase map at the primes}
Write \(\tau=\log Z,\ L=\log\log Z\). For all sufficiently large \(Z\)
the parameters below satisfy \(A\ge2\).
\begin{equation}\label{eq:params}
 A=\left\lfloor\frac{\sqrt L}{4\sqrt d}\right\rfloor,\quad
 H=A^2,\quad K=A^6,\quad \varepsilon=A^{-1/4},\quad
 \theta=1-\frac{\log2}{16}.
\end{equation}
Let \(\mathcal C\) consist of all the distinct \(c>1\) occurring with
nonzero coefficient in \(a_i n=k^2c,\ n\le H\). With \(m=|\mathcal C|\)
we have \(m\le dA^2\), \(c\le a_*A^2\), \(a_*=\max_i a_i\). Define
\(G:\Torus^m\to\mathbb R^d\), \(\Torus=\mathbb R/\mathbb Z\), by
substituting \(u_c\) in the model prefixes, keeping \(u_1=0\).
Then \(G(U)=(W_{a_i,H})_i\), and \(G((p\sqrt c\bmod1)_c)
=(F_H(p\sqrt{a_i}))_i\) exactly. Denote by \(\E_Z^{*}\) the dyadic
mean on \(p\equiv3\bmod4\) and set \(u(p)=(p\sqrt c\bmod1)_c\).

\begin{lemma}\label{lem:modes}
For every fixed \(b>0\),
\[
 (2K+1)^m \max_{0<|v|_\infty\le K}
   |\E_Z^{*}\ee(v\cdot u(p))|=o_{\mathbf a,b}(A^{-b}),
 \qquad v\in\mathbb Z^{\mathcal C}.
\]
In particular the phases of each fixed prefix are equidistributed
on its torus, for both dyadic and cumulative prime averages.
\end{lemma}
\begin{proof}
Put \(S_v=\sum_c v_c\sqrt c\). Distinct squarefree radicals, including
\(1\), are linearly independent over \(\mathbb Q\). One proof adjoins
the square roots of their prime factors successively. Suppose the
products of the preceding prime roots form a basis, with independent
sign changes. If a square root of the next prime lay in this field,
each sign change would fix it up to sign. It would be a simultaneous
eigenvector, hence a rational multiple of one basis monomial, since
distinct monomials have distinct sign characters. Squaring contradicts
unique factorization in \(\mathbb Q\). The degree thus doubles, the
monomial basis extends, and each old sign change extends with either
sign on the new root. This proves the assertion by induction.

Use the actual field \(\mathbb K=\mathbb Q(\sqrt c:c\in\mathcal C)\),
of degree \(D\le2^m\le\tau^{1-\theta}\). For \(v\ne0\) the four numbers
\(\alpha=S_v+j/4,\ 0\le j<4\), are irrational, so \(D\ge2\).
Every embedding has \(|\sigma(S_v)|\le V=mK\sqrt{a_*}A\).
Take a reduced Dirichlet approximant \(r/q\) to each \(\alpha\),
\(q\le Q=\lfloor\sqrt Z\rfloor\), \(|\alpha-r/q|\le1/(qQ)\).
The integer norm of the nonzero algebraic integer \(4qS_v+jq-4r\) gives
\[
 1\le 4q|\alpha-r/q|\,[12(V+1)q]^{D-1}.
\]
Indeed \(|r|\le q(V+7/4)\), and the other \(D-1\) conjugates,
counted with multiplicity, have the indicated bound. The selected
embedding clears the denominator \(4\) in each of the four cases. Hence
\[
 \log q\ge\frac{\log(Q/4)}{D-1}-\log(12(V+1))
 \ge \tfrac14\tau^\theta
\]
eventually, uniformly on the box, because \(V=O_{\mathbf a}(A^9)\) and
\(\log(Q/4)\ge\tau/3\).

Use \eqref{eq:primeest} with these denominators in the identity
\(\mathbf1_{p\equiv3\ (4)}=\tfrac14\sum_{j=0}^3\ee(j(p-3)/4)\).
The ratio of the two dyadic prime counts is bounded. Uniformly in every
nonzero mode, this bounds the magnitude of the dyadic mean by
\[
 O_{\mathbf a}\!\left(
 L_Z^{5/2}\big(e^{-\tau^\theta/8}+Z^{-1/5}+Z^{-1/4}\big)
 + Z^{-1/2}L_Z^2\right).
\]
Here \(q\le\sqrt Z\) and \(|\alpha-r/q|\le q^{-2}\) at every use of
\eqref{eq:MV}. The full number of modes has logarithm at most
\(dA^2\log(2A^6+1)=O(L\log L)=o(\tau^\theta)\).
This proves the mode bound. Each fixed prefix and mode is eventually
included by padding the mode with zeros. For a fixed nonzero mode
the cumulative mean also tends to zero. Sum dyadic means with their
actual weights down to a fixed threshold beyond which all means have
modulus below a given tolerance. The initial bounded sum divided by
\(P_3(T)\) tends to zero. Approximation by trigonometric
polynomials now proves equidistribution for continuous functions.
\end{proof}

\subsection{Approximation of rectangle indicators}
We prove the bound first for lower orthants. For a real endpoint \(y\),
let \(R_y^+\) be one up to \(y\), decrease linearly to zero at
\(y+\varepsilon\), and vanish thereafter. Let \(R_y^-=R_{y-\varepsilon}^+\).
Products of these ramps over coordinates bound the closed orthant
indicator above and below. Write \(R^\pm_y\) also for the products at
a vector endpoint \(y\). Their variation between \(z,z'\) is at most
\(\varepsilon^{-1}\sum_i|z_i-z_i'|\), by telescoping the products.
The harmonic \(k=\sqrt{a_i n/c}\) is at most \(\sqrt{a_i}A\).
Since \(\sum_{n\le H} w_n\ll A^{1/2}\), we have
\[
 \sum_{c,i}\|\partial_cG_i\|_\infty
 \le 2\sum_i\sum_{n\le H}\sqrt{a_i}A\,w_n
 \ll_{\mathbf a} A^{3/2}.
\]
This sum includes every occurrence of each shared phase.

Convolve \(R^\pm_y\circ G\) on the torus with a product of Fej\'er kernels.
The one-dimensional kernel has integral one and satisfies
\[
 \Phi_K(u)=\frac{1}{K+1}\left|\sum_{j=0}^K\ee(ju)\right|^2
 \le\min\left(K+1,\frac{1}{4(K+1)\|u\|_{\Torus}^2}\right).
\]
Integrating \(\|u\|_{\Torus}\Phi_K(u)\) gives \(O(\log(2K)/(K+1))\).
Changing one coordinate at a time gives uniform convolution error
\(O_{\mathbf a}(A^{3/2}\log(2K)/(\varepsilon K))\).
The convolution has the same integral, takes values in \([0,1]\),
and has Fourier coefficients of modulus at most one supported on
\(|v|_\infty\le K\). Lemma~\ref{lem:modes} therefore gives, uniformly
in the thresholds,
\[
 |\E_Z^*R_y^\pm(G(u(p)))-\E R_y^\pm(G(U))|
 \le D_Z\ll_{\mathbf a} A^{3/2}\log(2K)/(\varepsilon K)+A^{-2}.
\]

Put \(W=(W_{a_i})_i\). By Markov's inequality, the probabilities that
\(\|V_p-G(u(p))\|_\infty>\varepsilon\) and
\(\|W-G(U)\|_\infty>\varepsilon\), under their respective measures,
have sum at most
\[
 B_Z\ll_{\mathbf a}
 \varepsilon^{-2}\{A^{-1}\log^4(2A)+\mathcal E(Z)\}.
\]
Indeed the squared Euclidean norm is a sum of scalar squares, to which
\eqref{eq:dyadtail} and \eqref{eq:modeltail} apply. The choice
\(H=A^2<\lfloor Z^{1/12}\rfloor^2\) is valid eventually.
Let \(F(z)=\Prob(W\le z)\) coordinatewise. For the upper bound first
shift the empirical prefix endpoint by \(+\varepsilon\), majorize by
its upper ramp, transfer that ramp, and then compare the model prefix
to \(W\). The ramp costs one more \(\varepsilon\) and the model
residual a third. Using the lower ramp with reversed shifts gives
\[
 F(z-3\varepsilon\mathbf1)-D_Z-B_Z
 \le\Prob_Z^*(V_p\le z)\le
 F(z+3\varepsilon\mathbf1)+D_Z+B_Z ,
\]
where \(\Prob_Z^*\) is the measure of \(\E_Z^*\).
The changes in \(F\) have size \(O_{\mathbf a}(\varepsilon)\), by
Lemma~\ref{lem:density} and the union of the \(d\) marginal strips.
At \eqref{eq:params}, \(D_Z=o(A^{-1/4})\) and
\(B_Z\ll_{\mathbf a} A^{-1/2}\log^4(2A)+A^{1/2}\mathcal E(Z)
=o_{\mathbf a}(A^{-1/4})\). The dyadic orthant discrepancy
\(\delta_Z\) is thus \(O_{\mathbf a}((\log\log Z)^{-1/8})\).

Inclusion--exclusion costs at most \(2^d\delta_Z\) for any
half-open rectangle. Infinite endpoints follow by limits. A finite
coordinate hyperplane has zero model mass by Lemma~\ref{lem:density},
and empirical mass at most \(2\delta_Z\) by taking a left limit of
the marginal distribution function. Changing any of the at most \(2d\)
finite faces thus includes open, closed, mixed and degenerate rectangles
at total error at most \((2^d+4d)\delta_Z\).

Finally halve \(T\) successively until the lower endpoint \(Y\) lies
in \([\sqrt T,2\sqrt T)\). Use the same rectangle and model on each
of these dyadic blocks. At every lower endpoint \(Z\) in this partition,
\(\log\log Z\ge\log\log T-\log2\). The block errors are thus uniformly
of the required order, and their actual prime weights sum to at most one.
The initial segment has weight \(P_3(Y)/P_3(T)\ll T^{-1/2}\log T\).
This finishes the proof of Theorem~\ref{thm:joint}.

In the opening example, dividing the limiting
rectangle probability for the two independent coordinates by the
positive limiting probability of the conditioning interval yields
the stated conditional limit.

\end{document}